\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{dsfont}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={A three-qubit counterexample to the non-rotated Petz recovery bound for conditional mutual information},pdfauthor={Yan Ru Pei},pdfkeywords={conditional mutual information, Petz recovery map, quantum Markov chains, recoverability, sandwiched R\'enyi divergence, rigorous numerics}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}{Conjecture}
\newtheorem{question}[theorem]{Question}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Rp}{\mathcal R}
\newcommand{\one}{\mathds 1}
\newcommand{\ket}[1]{|#1\rangle}

\newcommand{\proj}[1]{|#1\rangle\!\langle #1|}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{A three-qubit counterexample to the non-rotated Petz\\recovery bound for conditional mutual information}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{November 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
Berta, Seshadreesan and Wilde observed that their conjectured monotonicity of R\'enyi conditional mutual informations would imply that the conditional mutual information \(I(A;C|B)_\rho\) of every positive-definite state is at least \(-\log F(\rho_{ABC},\Rp_{B\to BC}(\rho_{AB}))\), where \(\Rp_{B\to BC}\) is the plain, non-rotated Petz recovery map and \(F\) is the squared fidelity. This inequality is the Fawzi--Renner bound with the recovery map fixed to the Petz map; it has since been listed as open. We show that it is false. An explicit positive-definite three-qubit state with rational entries, built from three integer vectors and a small multiple of the identity, violates it by \(2.9\%\) of \(I\). The violation is certified by exact positivity over \(\Q\) and two independent rigorous evaluations. The mechanism is a conserved charge and a relative sign that the marginals cannot see: the Petz map rebuilds the corresponding coherence with the opposite sign. A one-parameter family of rank-three states, on the boundary of the positive-definite class, violates the inequality for every \(t\in(0,0.1508]\), by \(0.3101\,t^2+O(t^4\log(1/t))\) as \(t\to0\). As a consequence, the sandwiched R\'enyi conditional mutual information built from a state's own marginals is not monotone in the R\'enyi parameter. On positive-definite states the right side can exceed \(1.48118\) times the left; we ask whether this ratio is bounded.
\end{abstract}
\section{Introduction}

Let \(\rho=\rho_{ABC}\) be a state on \(\C^{d_A}\otimes\C^{d_B}\otimes\C^{d_C}\). Its conditional mutual information is
\[
 I(A;C|B)_\rho=S(\rho_{AB})+S(\rho_{BC})-S(\rho_B)-S(\rho_{ABC})\ge 0,
\]
with natural logarithms throughout; the inequalities below do not depend on the base. Write
\[
 \Rp_{B\to BC}(X)=\rho_{BC}^{1/2}\bigl(\rho_B^{-1/2}X\rho_B^{-1/2}\otimes\one_C\bigr)\rho_{BC}^{1/2}
\]
for the Petz recovery map of the partial trace over \(C\), extended by \(\one_A\), and \(F(\rho,\sigma)=\|\sqrt\rho\sqrt\sigma\|_1^2\) for the squared fidelity. By Petz's theorem \cite{petz86,petz88}, \(I(A;C|B)_\rho=0\) exactly when \(\rho_{ABC}=\Rp_{B\to BC}(\rho_{AB})\), and the structure of such quantum Markov chains is known \cite{hjpw}.

Fawzi and Renner proved a robust form \cite[Theorem~5.1]{fr}: for every \(\rho_{ABC}\) there is a channel \(\mathcal T_{B\to BC}\) with
\begin{equation}\label{eq:fr}
 I(A;C|B)_\rho\ \ge\ -\log F\bigl(\rho_{ABC},\mathcal T_{B\to BC}(\rho_{AB})\bigr).
\end{equation}
Explicit recovery maps followed. Sutter, Fawzi and Renner proved a bound of this type with a recovery map that depends only on \(\rho_{BC}\) \cite{sfr}. With the rotated Petz maps
\[
 \Rp^r_{B\to BC}(X)=\rho_{BC}^{(1+ir)/2}\bigl(\rho_B^{-(1+ir)/2}X\rho_B^{-(1-ir)/2}\otimes\one_C\bigr)\rho_{BC}^{(1-ir)/2},\qquad r\in\R,
\]
Wilde proved \(I(A;C|B)_\rho\ge-\log\sup_rF(\rho_{ABC},\Rp^r_{B\to BC}(\rho_{AB}))\) \cite[Theorem~4 and Corollary~8]{wilde}. Sutter, Tomamichel and Harrow bounded \(I(A;C|B)_\rho\) below by the measured relative entropy to a recovered state, with a convex combination of rotated Petz maps as the recovery map \cite{sth}. Junge, Renner, Sutter, Wilde and Winter proved \eqref{eq:fr} with \(-\log F(\rho,\Rp^r(\rho_{AB}))\) averaged against the density \(\beta_0(r)=\tfrac{\pi}{2}(\cosh\pi r+1)^{-1}\), and with a single universal map, the \(\beta_0\)-average of the \(\Rp^r\) \cite[Theorem~2.1, Remark~2.2 and Corollary~4.1]{jrsww}. Sutter, Berta and Tomamichel proved the bound with the measured relative entropy to that averaged map in place of \(-\log F\) \cite[(59)]{sbt}.

Berta, Seshadreesan and Wilde \cite{bsw} introduced R\'enyi conditional mutual informations and conjectured that they are monotone in the R\'enyi parameter \cite[Conjecture~34]{bsw}. They observed that this would give \eqref{eq:fr} with no rotation at all \cite[(8.39)--(8.41)]{bsw}:

\begin{conjecture}[Berta--Seshadreesan--Wilde]\label{conj:bsw}
For every positive-definite \(\rho_{ABC}\),
\begin{equation}\label{eq:bsw}
 I(A;C|B)_\rho\ \ge\ G(\rho):=-\log F\bigl(\rho_{ABC},\Rp_{B\to BC}(\rho_{AB})\bigr).
\end{equation}
\end{conjecture}

We use the labelling of the recoverability literature, in which \(C\) is recovered from \(B\). In the labelling of \cite{bsw}, where \(C\) is the conditioning system and \(A\) is recovered, their systems \((A,B,C)\) are our \((C,A,B)\); the inequality and the fidelity convention are unchanged. Li and Winter state \eqref{eq:bsw} and call it open \cite[(15)]{lw}, and Hirche writes that it seems to be the only remaining conjectured strengthening of the known bounds that is not known to be wrong \cite[(5.15)]{hirche}. Through the trace-distance bounds \cite[(8.42)--(8.43)]{bsw} it would also imply Kim's conjecture \cite[(13)]{lw} up to constants.

\begin{theorem}\label{thm:main}
Conjecture~\ref{conj:bsw} is false. In \(\C^2\otimes\C^2\otimes\C^2\), with basis order \(\ket{abc}=\ket a_A\ket b_B\ket c_C\), let
\[
 \psi=10\ket{000}+\ket{011}+\ket{110},\qquad \varphi=\ket{001}-\ket{100},
\]
\begin{equation}\label{eq:state}
 \rho=\frac{1}{105.008}\Bigl(\proj\psi+\proj{010}+\proj\varphi+10^{-3}\,\one\Bigr).
\end{equation}
Then \(\rho\) is a positive-definite state with rational entries, and
\[
 I(A;C|B)_\rho=0.019960899516361317\ldots\ <\ G(\rho)=0.020541509915328168\ldots
\]
The difference is \(I-G=-5.806\times10^{-4}\), that is \(-2.9\%\) of \(I\).
\end{theorem}

The numbers carry rigorous error bounds far below the digits shown (Section~\ref{sec:cert}). The state is invariant under exchanging \(A\) and \(C\), so it also violates the mirror form of \eqref{eq:bsw} with \(\Rp_{B\to AB}(\rho_{BC})\), and for this state the orientation plays no role. For the conjecture as a whole, the two orientations are in any case exchanged by swapping \(A\) and \(C\).

Several neighboring statements were known to fail. With the relative entropy between \(\rho_{ABC}\) and \(\Rp_{B\to BC}(\rho_{AB})\) in place of \(G(\rho)\), the bound fails already for qubits, by numerical counterexamples of Kim reported in \cite[p.~9]{lw}. Even the relative entropy to the best recovery channel can exceed \(I(A;C|B)\), as Fawzi and Fawzi showed \cite[Section~5]{ff}. Seshadreesan, Berta and Wilde derived, from an analogous monotonicity conjecture, a version for positive-definite states \(\rho,\sigma\) and strict channels \(\mathcal N\) (those for which \(\mathrm{id}\otimes\mathcal N\) maps positive-definite operators to positive-definite ones): \(D(\rho\|\sigma)-D(\mathcal N(\rho)\|\mathcal N(\sigma))\ge-\log F(\rho,\Rp_{\sigma,\mathcal N}(\mathcal N(\rho)))\) \cite[Conjecture~26 and (6.24)]{sbw}, \cite[(16)]{lw}. Bhattacharya refuted this general version with a pure qubit state and the diagonal pinching \cite[Example~1]{bh}. Since \(\sigma\) and \(\mathcal N(\sigma)\) are positive definite there, positive-definite perturbations of his state violate it too, by continuity. Conjecture~\ref{conj:bsw} is its instance \(\sigma=\one_A/d_A\otimes\rho_{BC}\), \(\mathcal N=\Tr_C\), and had, as far as we know, stayed open.

Section~\ref{sec:counterexample} gives the consequence for \cite[Conjecture~34]{bsw}. Section~\ref{sec:mechanism} explains the violation through a conserved charge and a relative sign, and proves that a one-parameter family of rank-\(3\) states violates \eqref{eq:bsw} for all small parameters, with explicit range and leading order. Section~\ref{sec:constant} gives what survives: pure states satisfy \eqref{eq:bsw}; along every line through the maximally mixed state on which \(I\) vanishes exactly to second order, \(G/I\to1/2\); and \(G\le c\,I\) can hold only with \(c\ge1.48118\). Section~\ref{sec:cert} describes the certification.

\section{The counterexample and R\'enyi monotonicity}\label{sec:counterexample}

Let \(\rho_\star=\frac1{105}\bigl(\proj\psi+\proj{010}+\proj\varphi\bigr)\), a state of rank \(3\). The state of Theorem~\ref{thm:main} is \(\rho=(1-\delta)\rho_\star+\delta\,\one/8\) with \(\delta=1/13126\), so its smallest eigenvalue is \(\delta/8=1/105008\). In the basis order \(000,001,\dots,111\), the matrix \(105.008\,\rho\) has diagonal
\[
 (100.001,\ 1.001,\ 1.001,\ 1.001,\ 1.001,\ 0.001,\ 1.001,\ 0.001).
\]
Its only nonzero off-diagonal entries are \(10\) at \((000,011)\) and \((000,110)\), \(1\) at \((011,110)\) and \(-1\) at \((001,100)\), with their transposes. The state \(\rho_\star\) is not positive definite, so it is outside the class of Conjecture~\ref{conj:bsw}. Its marginal \(105\,\rho_{\star B}=\mathrm{diag}(102,3)\) is invertible, however, so \(G(\rho_\star)\) is defined, and \(\rho_\star\) violates \eqref{eq:bsw} by more than \(\rho\) does. Table~\ref{tab:main} lists both states. The weight of the identity matters: in floating point, the convex mixture \((1-10^{-3})\rho_\star+10^{-3}\,\one/8\) satisfies \eqref{eq:bsw}.

\begin{table}[h]
\centering
\begin{tabular}{lll}
\toprule
 & \(\rho_\star\) (rank \(3\)) & \(\rho\) of Theorem~\ref{thm:main} \\
\midrule
\(\lambda_{\min}(\rho)\) & \(0\) & \(1/105008\) \\
\(I(A;C|B)\) & \(0.020100364995085335180\) & \(0.019960899516361317500\) \\
\(G=-\log F(\rho,\Rp_{B\to BC}(\rho_{AB}))\) & \(0.021426780783794098223\) & \(0.020541509915328168409\) \\
\(I-G\) & \(-1.32641579\times10^{-3}\) & \(-5.80610399\times10^{-4}\) \\
\(G/I\) & \(1.06598964\) & \(1.02908739\) \\
\bottomrule
\end{tabular}
\caption{Certified values. The smallest eigenvalues are exact; the other entries are correctly rounded to the digits shown from rigorous enclosures of width below \(10^{-20}\).}\label{tab:main}
\end{table}

Two further rational states with denominators \(10^4\) and \(10^5\), found by numerical search over three-qubit states, violate \eqref{eq:bsw} by \(3.7\%\) and \(7.6\%\) of \(I\). They are certified by the same two methods and included in the archive. In floating point, all three states satisfy the weaker trace-distance consequences \cite[(8.42)--(8.43)]{bsw} of \eqref{eq:bsw} by wide margins.

\paragraph{Conjecture~34 of \cite{bsw}.} For \(\alpha\in(0,1)\cup(1,\infty)\), Berta, Seshadreesan and Wilde define the sandwiched R\'enyi conditional mutual information of a state with respect to its own marginals \cite[(6.1)--(6.2) and (8.9)]{bsw}. In our labelling it reads
\[
 \widetilde I_\alpha(\rho)=\frac{\alpha}{\alpha-1}\log\Bigl\|\rho^{1/2}\rho_{BC}^{\frac{1-\alpha}{2\alpha}}\rho_B^{\frac{\alpha-1}{2\alpha}}\rho_{AB}^{\frac{1-\alpha}{\alpha}}\rho_B^{\frac{\alpha-1}{2\alpha}}\rho_{BC}^{\frac{1-\alpha}{2\alpha}}\rho^{1/2}\Bigr\|_\alpha ,
\]
where \(\|X\|_\alpha=(\Tr|X|^\alpha)^{1/\alpha}\) is the Schatten \(\alpha\)-(quasi-)norm and identities on the missing systems are implicit. At \(\alpha=1/2\) the operator inside the norm is \(\rho^{1/2}\Rp_{B\to BC}(\rho_{AB})\rho^{1/2}\), so \(\widetilde I_{1/2}(\rho)=G(\rho)\) \cite[(6.43)--(6.45) and (6.57)]{bsw}. For positive-definite \(\rho\), \(\widetilde I_\alpha(\rho)\to I(A;C|B)_\rho\) as \(\alpha\to1\) \cite[Corollary~21]{bsw}. Conjecture~34 of \cite{bsw} asserts in (8.2) that \(\alpha\mapsto\widetilde\Delta_\alpha(\rho_{ABC},\tau_{AC},\omega_C,\theta_{BC})\), the sandwiched quantity of \cite[(6.1)--(6.2)]{bsw}, is non-decreasing for all positive-definite arguments. Its instance with the marginals of \(\rho\), \((\tau_{AC},\omega_C,\theta_{BC})=(\rho_{AC},\rho_C,\rho_{BC})\) in the labels of \cite{bsw}, is \(\widetilde I_\alpha(\rho)\). This is the instance from which \cite{bsw} derive \eqref{eq:bsw}.

\begin{corollary}\label{cor:conj34}
For the state \(\rho\) of Theorem~\ref{thm:main} there is \(\beta\in(1/2,1)\) with \(\widetilde I_\beta(\rho)<\widetilde I_{1/2}(\rho)\). Hence inequality (8.2) of \cite[Conjecture~34]{bsw} fails for a positive-definite three-qubit state and its own marginals.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:main}, \(\widetilde I_{1/2}(\rho)=G(\rho)>I(A;C|B)_\rho=\lim_{\alpha\to1}\widetilde I_\alpha(\rho)\). So \(\widetilde I_\beta(\rho)<\widetilde I_{1/2}(\rho)\) for every \(\beta<1\) close enough to \(1\).
\end{proof}

We claim nothing new for (8.2) with general arguments, for which Bhattacharya's counterexample to the general-channel version \cite[Example~1]{bh} may already settle the question; we do not pursue this. We also claim nothing about the non-sandwiched monotonicity (8.1) of \cite{bsw}, or about the optimized R\'enyi conditional mutual information \cite[(6.13)]{bsw}.

\section{Mechanism: a conserved charge and a relative sign}\label{sec:mechanism}

Consider the five-parameter family, with \(b,c,q,x,z\ge0\),
\[
 \rho(b,c,q,x,z)=\frac1N\bigl(\proj{v_0}+\proj{v_-}+\proj{v_+}\bigr),\qquad
 \begin{aligned}
 v_0&=\ket{000}+b\ket{011}+c\ket{110},\\
 v_-&=q\ket{010},\qquad v_+=x\ket{001}-z\ket{100},
 \end{aligned}
\]
with \(N=1+b^2+c^2+q^2+x^2+z^2\). Then \(\rho_\star=\rho(\tfrac1{10},\dots,\tfrac1{10})\), and we write \(\rho_t=\rho(t,t,t,t,t)\).

\paragraph{Charge sectors.} Let \(n=\proj1\) and \(Q=n_A-n_B+n_C\). The vectors \(v_0,v_-,v_+\) have charge \(0,-1,+1\), so \(\rho\) commutes with \(U_\theta=e^{i\theta n}\otimes e^{-i\theta n}\otimes e^{i\theta n}\) for every \(\theta\). Then \(\rho_{AB}\), \(\rho_{BC}\) and \(\rho_B\) commute with the corresponding factors of \(U_\theta\), and so does \(\sigma=\Rp_{B\to BC}(\rho_{AB})\). Both \(\rho\) and \(\sigma\) are therefore block diagonal in \(Q\), and \(\|\sqrt\rho\sqrt\sigma\|_1=\sum_Q\|\sqrt{\rho_Q}\sqrt{\sigma_Q}\|_1\). In each occupied sector \(\rho\) has rank one, and \(\|\sqrt{P}\sqrt\sigma\|_1=\langle w|\sigma|w\rangle^{1/2}\) for \(P=\proj w\). Writing \(\tilde\sigma=N\sigma\), which is the Petz formula applied to the unnormalized marginals, we get
\begin{equation}\label{eq:sectors}
 F(\rho,\sigma)^{1/2}=\frac{F_0+F_-+F_+}{N},\qquad F_0=\langle v_0|\tilde\sigma|v_0\rangle^{1/2},\quad F_\pm=\langle v_\pm|\tilde\sigma|v_\pm\rangle^{1/2}.
\end{equation}

\paragraph{The sign.} The basis vectors \(\ket{001}\) and \(\ket{100}\) in \(v_+\) differ on both \(A\) and \(C\). Their coherence therefore disappears from \(\rho_{AB}\) and from \(\rho_{BC}\), and the sign of \(z\) changes neither the marginals nor the spectrum of \(\rho\). Hence \(I(A;C|B)\) and \(\sigma\) are the same for \(v_+\) and for \(v_+'=x\ket{001}+z\ket{100}\). Only \(F_+\) changes:
\[
 F_+^2=x^2\tilde\sigma_{001,001}+z^2\tilde\sigma_{100,100}-2xz\,\tilde\sigma_{001,100},
\]
and the sign of the last term flips. The Petz map transports the amplitude of \(\ket{001}\) to \(\ket{100}\) through the two coherences of \(v_0\). The marginal \(\rho_{BC}\) carries \(b\) between \(\ket{00}_{BC}\) and \(\ket{11}_{BC}\), and \(\rho_{AB}\) carries \(c\) between \(\ket{00}_{AB}\) and \(\ket{11}_{AB}\). One finds
\[
 \tilde\sigma_{001,100}=\frac{bcx}{\sqrt{1+(b+z)^2}\,\sqrt{(1+x^2+z^2)(b^2+c^2+q^2)}}>0 .
\]
Indeed, only one product of matrix entries contributes,
\[
 \tilde\sigma_{001,100}=(N\rho_{BC})^{1/2}_{01,01}\,(N\rho_B)^{-1/2}_{0}\,(N\rho_{AB})_{00,11}\,(N\rho_B)^{-1/2}_{1}\,(N\rho_{BC})^{1/2}_{11,00},
\]
and its factors are \(x\), \((1+x^2+z^2)^{-1/2}\), \(c\), \((b^2+c^2+q^2)^{-1/2}\) and \(b/\sqrt{1+(b+z)^2}\). The last is the off-diagonal entry of the square root of the block \(\bigl(\begin{smallmatrix}1+z^2&b\\ b&b^2\end{smallmatrix}\bigr)\) of \(N\rho_{BC}\) on \(\{\ket{00},\ket{11}\}\).
The recovered coherence has the sign of \(bc\), while \(\rho\) carries \(-xz<0\). With the minus sign in \(v_+\), the recovery is anti-aligned with the state in the charge-one sector. So \(F_+\) is smaller and \(G\) larger than with the plus sign, while \(I\) does not depend on the sign.

\paragraph{The family \(\rho_t\).} Every \(\rho_t\) has rank \(3\), so it lies on the boundary of the class in Conjecture~\ref{conj:bsw}. Its marginal \(\rho_{t,B}\) is invertible, so \eqref{eq:bsw} still makes sense for it, and every violation transfers to the positive-definite states \((1-\delta)\rho_t+\delta\one/8\) for small enough \(\delta=\delta(t)>0\), by continuity of \(I\) and \(G\). Write \(u=t^2\), so \(N=1+5u\), and \(s=\sqrt{(1+2u)(1+4u)}\). The unnormalized marginals are
\[
 N\rho_{AB}=\proj{\chi}+u\proj{00}+2u\proj{01}+u\proj{10},\qquad N\rho_B=\mathrm{diag}(1+2u,3u),
\]
with \(\ket\chi=\ket{00}+t\ket{11}\), and \(N\rho_{BC}\) is the same as \(N\rho_{AB}\) with the weights on \(\ket{01}\) and \(\ket{10}\) exchanged.

\begin{lemma}\label{lem:sigma}
For \(t>0\), the charge-one entries of \(\tilde\sigma=N\Rp_{B\to BC}(\rho_{t,AB})\) are
\[
 \tilde\sigma_{001,001}=\frac{u(1+u)}{1+2u},\qquad \tilde\sigma_{100,100}=\frac{2u(2+3u)}{3(1+4u)},\qquad \tilde\sigma_{001,100}=\frac{u}{\sqrt3\,s},
\]
and the sector values in \eqref{eq:sectors} are \(F_-=2u/\sqrt3\), \(F_+^2=u^2\Phi(u)\) and \(F_0^2=\Omega(u)\), where
\[
 \Phi(u)=\frac{7/3+29u/3+8u^2}{s^2}-\frac{2}{\sqrt3\,s},\qquad \Omega(u)=1+\frac{5u}3+\frac{4u^2}3+\frac{u^2(1-u)}{3s^2}+\frac{2\sqrt6\,u(1+3u)}{3s}.
\]
\end{lemma}

\begin{proof}
The marginals are block diagonal, with one \(2\times2\) block \(T=\bigl(\begin{smallmatrix}1+u&t\\ t&u\end{smallmatrix}\bigr)\) on \(\{\ket{00},\ket{11}\}\). Since \(\det T=u^2\), we have \(T^{1/2}=(T+u\one)/\sqrt{1+4u}\). Multiplying out \(\Rp_{B\to BC}\) gives the entries, and the quadratic forms \(\langle v_Q|\tilde\sigma|v_Q\rangle\) give the sector values. The archive contains a symbolic derivation from the \(8\times8\) definition, with an exact check of the identities.
\end{proof}

\begin{proposition}\label{prop:family}
Let \(G_2=\frac{25}{3}-2\sqrt{\tfrac23}-\frac4{\sqrt3}-2\sqrt{\tfrac73-\tfrac2{\sqrt3}}=2.2196419755\ldots\) and \(c_0=G_2-\log\tfrac{27}4=0.3100994706\ldots\). As \(t\to0\),
\[
 I(A;C|B)_{\rho_t}=t^2\log\tfrac{27}{4}+O\bigl(t^4\log\tfrac1t\bigr),\qquad G(\rho_t)=G_2t^2+O(t^4),
\]
so \(I-G=-c_0t^2+O(t^4\log\frac1t)\). Moreover \(I(A;C|B)_{\rho_t}<G(\rho_t)\) for every \(t\in(0,0.150828]\).
\end{proposition}

\begin{proof}
Let \(\eta(x)=-x\log x\). The nonzero spectra of \(N\rho_t\), \(N\rho_{AB}=N\rho_{BC}\) and \(N\rho_B\) are \(\{1+2u,u,2u\}\), \(\{\lambda_+,\lambda_-,u,2u\}\) and \(\{1+2u,3u\}\), where \(\lambda_\pm\) are the roots of \(\lambda^2-(1+2u)\lambda+u^2\). The terms \(\log N\) cancel in \(I\), so
\[
 N\,I(A;C|B)_{\rho_t}=\eta(u)+\eta(2u)-\eta(3u)+2\bigl[\eta(\lambda_-)+\eta(\lambda_+)-\eta(1+2u)\bigr].
\]
The first three terms sum to \(u\log\frac{27}{4}\) exactly. Since \(\lambda_+\ge1\) and \(\lambda_-=u^2/\lambda_+\le u^2\), the mean value theorem gives \(0\le\eta(\lambda_+)-\eta(1+2u)\le\lambda_-(1+2u)\). For \(u\le e^{-1}\), also \(0<\eta(\lambda_-)\le\eta(u^2)\). Hence
\begin{equation}\label{eq:Iup}
 0\le N\,I-u\log\tfrac{27}{4}\le 4u^2\log\tfrac1u+2u^2(1+2u).
\end{equation}
The \(t^4\log\frac1t\) term comes only from \(2\eta(\lambda_-)\), and its coefficient is \(8\).

For \(G\), Lemma~\ref{lem:sigma} gives \(F_0=\sqrt{\Omega(u)}=1+\bigl(\tfrac56+\sqrt{\tfrac23}\bigr)u+O(u^2)\) and \(F_+=u\sqrt{\Phi(u)}=u\sqrt{\Phi_0}+O(u^2)\), with \(\Phi_0=\Phi(0)=\frac73-\frac2{\sqrt3}\). By \eqref{eq:sectors},
\[
 F(\rho_t,\sigma)^{1/2}=\frac{F_0+F_-+F_+}{1+5u}=1-\frac{G_2}{2}u+O(u^2),
\]
and \(G=-2\log F^{1/2}=G_2u+O(u^2)\). This proves the expansion.

For an explicit range, bound each term. Since
\[
 \Phi(u)-\Phi_0=\tfrac73\bigl(\tfrac1{s^2}-1\bigr)+\tfrac2{\sqrt3}\bigl(1-\tfrac1s\bigr)+\frac{29u/3+8u^2}{s^2}
\]
and \(\tfrac2{\sqrt3}(1-\tfrac1s)\le\tfrac73(1-\tfrac1{s^2})\) for \(s\ge1\), we have \(\Phi(u)-\Phi_0\le u(29/3+8u)\). With \(s\ge1\) and \(\sqrt{1+y}\le1+y/2\) this gives
\[
 F_0+F_-+F_+\le1+\Bigl(5-\frac{G_2}2\Bigr)u+K(u)u^2,\qquad K(u)=\frac{5/3+2\sqrt6}{2}+\frac{29/3+8u}{2\sqrt{\Phi_0}}.
\]
With \(-2\log x\ge2(1-x)\) and \((1+5u)^{-1}\ge1-5u\) this gives \(G\ge G_2u-(2K(u)+5G_2)u^2\) whenever \(G_2u\ge2K(u)u^2\), which holds for \(u\le1/400\). Combined with \eqref{eq:Iup} and \(I\le NI\),
\[
 I-G\le-u\bigl(c_0-E(u)\bigr),\qquad E(u)=u\Bigl(4\log\tfrac1u+2+4u+2K(u)+5G_2\Bigr).
\]
\(E\) is increasing on \((0,e^{-1})\), and \(E(1/400)=0.13141\ldots<c_0\). So \(I<G\) for \(0<t\le1/20\). For \(t\in[1/20,\,0.150828]\), rigorous ball-arithmetic evaluation of the exact expressions of Lemma~\ref{lem:sigma} and of \(N\,I\) on a subdivision into rational cells certifies \(I-G<0\) (Section~\ref{sec:cert}).
\end{proof}

The difference \(I-G\) changes sign between \(t=0.15082889\), where it is negative, and \(t=0.1508289\), where it is positive. The rank-3 state \(\rho_\star=\rho_{1/10}\) lies inside the violating range. As \(t\to0\) the ratio \(G/I\) tends to \(G_2/\log\frac{27}{4}=1.16239\). With the sign of \(v_+\) flipped, \(F_+=u\sqrt{7/3+2/\sqrt3}+O(u^2)\), and the coefficient \(G_2\) drops to \(0.6557\), well below \(\log\frac{27}{4}=1.9095\): flipping the sign removes the violation at order \(t^2\).

\section{The best constant and what survives}\label{sec:constant}

Since \eqref{eq:bsw} fails, one may ask for the weaker bound \(G(\rho)\le c\,I(A;C|B)_\rho\). Let
\[
 c^*=\sup\Bigl\{\frac{G(\rho)}{I(A;C|B)_\rho}:\ \rho_{ABC}>0,\ I(A;C|B)_\rho>0\Bigr\},
\]
the supremum over positive-definite states in all finite dimensions.

\begin{proposition}\label{prop:constant}
\(c^*\ge1.48118\).
\end{proposition}

\begin{proof}
With \(v_0,v_-,v_+\) as in Section~\ref{sec:mechanism} and \((b,c,q,x,z)=(10^{-4},10^{-4},10^{-2},\,10454\cdot10^{-10},\,6192\cdot10^{-10})\), let
\[
 \rho_1=\frac{\proj{v_0}+\proj{v_-}+\proj{v_+}+10^{-30}\,\one}{N+8\cdot10^{-30}} .
\]
This is a positive-definite state with rational entries. Both methods of Section~\ref{sec:cert} certify, to the digits shown,
\[
 I(A;C|B)_{\rho_1}=1.84536154465\times10^{-12},\qquad G(\rho_1)=2.73331350786\times10^{-12},
\]
and \(G(\rho_1)/I(A;C|B)_{\rho_1}\ge1.4811804850>1.48118\).
\end{proof}

The rank-\(3\) state with \(10^{-30}\) replaced by \(0\) has ratio \(1.4811804864\ldots\), so the identity term changes the ratio by less than \(2\times10^{-9}\). The certified state has very small \(I\). We do not know how large the ratio can become as \(I\to0\).

\begin{question}
Is \(c^*\) finite? Equivalently, is there a constant \(c\) such that every positive-definite \(\rho_{ABC}\) satisfies
\[
 I(A;C|B)_\rho\ \ge\ -\frac1c\log F\bigl(\rho_{ABC},\Rp_{B\to BC}(\rho_{AB})\bigr)?
\]
\end{question}

Three things do survive. First, the bound holds for pure states. This follows from monotonicity in \(\alpha\) of the sandwiched R\'enyi divergence \(\widetilde D_\alpha\) \cite{mdsft,wwy}, proved in \cite[Theorem~7]{mdsft} and, for \(\alpha>1\), in \cite[Theorem~7]{beigi}.

\begin{proposition}\label{prop:pure}
For every pure state \(\psi_{ABC}\) with \(\rho_B=\Tr_{AC}\proj\psi\) invertible, \(I(A;C|B)_\psi\ge G(\psi)\). Equality holds for \(\sum_i\sqrt{p_i}\ket{iii}\) exactly when \(p\) is uniform.
\end{proposition}

\begin{proof}
By the Schmidt decomposition across \(A|BC\), \((\one_A\otimes\rho_{BC}^{1/2})\psi=(\rho_A^{1/2}\otimes\one_{BC})\psi\). Since \(\proj\psi\) is pure, \(F(\psi,\sigma)=\langle\psi|\sigma|\psi\rangle\). With \(\sigma=\Rp_{B\to BC}(\rho_{AB})\),
\[
 F(\psi,\sigma)=\langle\psi|\rho_A^{1/2}\rho_B^{-1/2}\rho_{AB}\rho_B^{-1/2}\rho_A^{1/2}|\psi\rangle=\Tr\bigl[\rho_{AB}K\rho_{AB}K\bigr],\qquad K=\rho_A^{1/2}\otimes\rho_B^{-1/2}.
\]
Let \(\tau=\rho_A^{-1}\otimes\rho_B\), with the inverse taken on the support of \(\rho_A\); note that \(\operatorname{supp}\rho_{AB}\subseteq\operatorname{supp}\rho_A\otimes\C^{d_B}\). Then \(K=\tau^{-1/2}\), so \(\log F(\psi,\sigma)=\widetilde D_2(\rho_{AB}\|\tau)\). Since \(S(\rho_{BC})=S(\rho_A)\) and \(S(\psi)=0\), we have \(I(A;C|B)_\psi=S(\rho_{AB})+S(\rho_A)-S(\rho_B)=-D(\rho_{AB}\|\tau)\). Hence
\[
 I(A;C|B)_\psi-G(\psi)=\widetilde D_2(\rho_{AB}\|\tau)-D(\rho_{AB}\|\tau)\ge0,
\]
because \(\widetilde D_\alpha\) is non-decreasing in \(\alpha\) and tends to \(D\) as \(\alpha\to1\) \cite[Theorems~5 and~7]{mdsft}; both hold for unnormalized \(\tau\). For \(\psi=\sum_i\sqrt{p_i}\ket{iii}\) one finds \(\tau=\one\) on the support of \(\rho_{AB}=\sum_ip_i\proj{ii}\), and the difference is \(H(p)-H_2(p)\), the Shannon entropy minus the collision entropy.
\end{proof}

Second, consider states near the maximally mixed state. Let \(d=d_Ad_Bd_C\), let \(Y\) be Hermitian and traceless, and let \(Y^\circ\) be its Hilbert--Schmidt projection onto the orthogonal complement of the span of the operators \(X_{AB}\otimes\one_C\) and \(\one_A\otimes X_{BC}\). The ratio tends to \(1/2\) along every direction \(Y\) with \(Y^\circ\ne0\); directions with \(Y^\circ=0\), along which both sides vanish to second order, are not decided here.

\begin{proposition}\label{prop:mixed}
For \(\rho_\varepsilon=(\one+\varepsilon Y)/d\), as \(\varepsilon\to0\),
\[
 I(A;C|B)_{\rho_\varepsilon}=\frac{\varepsilon^2}{2d}\|Y^\circ\|_2^2+O(\varepsilon^3),\qquad G(\rho_\varepsilon)=\frac{\varepsilon^2}{4d}\|Y^\circ\|_2^2+O(\varepsilon^3).
\]
In particular \(G/I\to1/2\) whenever \(Y^\circ\ne0\).
\end{proposition}

\begin{proof}
Let \(P_{AB}\), \(P_{BC}\) and \(P_B\) be the Hilbert--Schmidt orthogonal projections onto operators of the form \(X_{AB}\otimes\one_C\), \(\one_A\otimes X_{BC}\) and \(\one_A\otimes X_B\otimes\one_C\). They commute, \(P_{AB}P_{BC}=P_B\), and \(Y^\circ=(1-P_{AB})(1-P_{BC})Y\). Since \(S((\one+\varepsilon Z)/k)=\log k-\frac{\varepsilon^2}{2k}\Tr Z^2+O(\varepsilon^3)\) for traceless \(Z\) on \(\C^k\), the four entropies give
\[
 I=\tfrac{\varepsilon^2}{2d}\bigl(\|Y\|_2^2-\|P_{AB}Y\|_2^2-\|P_{BC}Y\|_2^2+\|P_BY\|_2^2\bigr)+O(\varepsilon^3)=\tfrac{\varepsilon^2}{2d}\|Y^\circ\|_2^2+O(\varepsilon^3).
\]
Expanding the square roots in the Petz map gives \(\sigma=\Rp_{B\to BC}(\rho_{\varepsilon,AB})=\rho_\varepsilon-\frac{\varepsilon}{d}Y^\circ+O(\varepsilon^2)\), and \(\sigma\) has trace one. To expand the fidelity, write \(\sigma=(\one+\varepsilon W)/d\), with \(W\) Hermitian, traceless and bounded uniformly in \(\varepsilon\) (here \(\Tr W=0\) because \(\sigma\) has trace one). Then
\[
 M=(\one+\varepsilon Y)^{1/2}(\one+\varepsilon W)(\one+\varepsilon Y)^{1/2}=\one+\varepsilon(Y+W)+\tfrac{\varepsilon^2}{2}(YW+WY)+O(\varepsilon^3),
\]
so \(\Tr M^{1/2}=d-\tfrac{\varepsilon^2}{8}\|Y-W\|_2^2+O(\varepsilon^3)\), because \(\Tr Y=\Tr W=0\). Hence
\[
 -\log F(\rho_\varepsilon,\sigma)=-2\log\bigl(\Tr M^{1/2}/d\bigr)=\tfrac{\varepsilon^2}{4d}\|Y-W\|_2^2+O(\varepsilon^3)=\tfrac d4\|\rho_\varepsilon-\sigma\|_2^2+O(\varepsilon^3).
\]
Since \(\rho_\varepsilon-\sigma=\frac{\varepsilon}{d}Y^\circ+O(\varepsilon^2)\), this gives the formula for \(G\).
\end{proof}

Third, the proved rotated bounds hold for our states, as they must. For the state of Theorem~\ref{thm:main}, a floating-point evaluation on a grid of \(241\) rotation parameters \(r\in[-3,3]\) gives \(0.0062\) as the minimum over the grid of \(-\log F(\rho,\Rp^r_{B\to BC}(\rho_{AB}))\), at \(r\approx0.78\). It also gives \(\int\beta_0(r)\bigl(-\log F(\rho,\Rp^r(\rho_{AB}))\bigr)\,dr=0.0139\). Both are well below \(I=0.0200\), as \cite{wilde,jrsww} require.

\section{Certification}\label{sec:cert}

Every state for which a value is claimed has rational entries. Symmetry and unit trace are checked exactly. Positive definiteness is checked by an \(LDL^{\mathsf T}\) factorization over \(\Q\) with all pivots positive. For the rank-\(3\) states, an explicit factorization \(\rho=\sum_{k=1}^3w_ku_ku_k^{\mathsf T}\) is checked exactly instead. The two sides of \eqref{eq:bsw} are then enclosed by two independent programs, which share no code and use different algorithms. A violation is certified when the upper end of the enclosure of \(I(A;C|B)\) lies below the lower end of the enclosure of \(G\).

\paragraph{Method 1: eigenvector enclosures.} This method uses interval arithmetic at 256 bits (mpmath \cite{mpmath}). For each symmetric matrix \(M\) needed, an approximate orthogonal eigenbasis \(\widetilde Q\) is computed, and \(\widetilde Q^{\mathsf T}M\widetilde Q\) is enclosed entrywise. Weyl's perturbation theorem \cite{bhatia} bounds its eigenvalues by its diagonal, with error at most the Frobenius norm of the off-diagonal part. Ostrowski's theorem \cite{hj} transfers these bounds to \(M\), with relative error \(\|\widetilde Q^{\mathsf T}\widetilde Q-\one\|_F\). This encloses the spectra of \(\rho\) and its marginals, hence the entropies. Square roots are enclosed by a residual bound: if \(\widetilde S\) is symmetric, \(X>0\) and \(\lambda_{\min}(\widetilde S)+\lambda_{\min}(X)^{1/2}>0\), then
\[
 \|\widetilde S-X^{1/2}\|_F\le\frac{\|\widetilde S^2-X\|_F}{\lambda_{\min}(\widetilde S)+\lambda_{\min}(X)^{1/2}} .
\]
This holds because \(\Delta\mapsto\widetilde S\Delta+\Delta X^{1/2}\) is self-adjoint on Hilbert--Schmidt space with spectrum \(\{a_i+b_j\}\), where \(a_i\) and \(b_j\) are the eigenvalues of \(\widetilde S\) and \(X^{1/2}\). The bound is applied to \(\rho_{BC}^{1/2}\) and to \((\rho_B^{-1})^{1/2}\), with \(\rho_B^{-1}\) computed exactly. Finally, with \(\rho=LDL^{\mathsf T}\), \(\|\sqrt\rho\sqrt\sigma\|_1=\sum_k\sqrt{\mu_k}\), where \(\mu_k\) are the eigenvalues of \(D^{1/2}L^{\mathsf T}\sigma LD^{1/2}\), which has the same spectrum as \(\rho^{1/2}\sigma\rho^{1/2}\).

\paragraph{Method 2: exact polynomials.} This method uses ball arithmetic in Arb \cite{arb}, at 320 bits for states with simple spectra and at 640 bits otherwise. The characteristic polynomials of \(\rho\), \(\rho_{AB}\), \(\rho_{BC}\) and \(\rho_B\) are computed exactly over \(\Q\) by two implementations, FLINT \cite{flint} and SymPy \cite{sympy}, whose coefficients must agree. A squarefree factorization separates the distinct eigenvalues and their multiplicities. Root balls from Arb are converted to rational intervals, each shown by an exact Sturm count to contain exactly one root, and checked to be pairwise disjoint. Matrix functions use Sylvester's interpolation formula \(f(X)=\sum_if(\lambda_i)\prod_{j\ne i}(X-\lambda_j)/(\lambda_i-\lambda_j)\) over the distinct eigenvalues, which is valid for symmetric \(X\). The root fidelity \(\sqrt F=\|\sqrt\rho\sqrt\sigma\|_1\) is bounded above by Alberti's inequality \cite{alberti}: for every \(Y>0\),
\[
 \|\sqrt\rho\sqrt\sigma\|_1\le\tfrac12\bigl(\Tr\rho Y+\Tr\sigma Y^{-1}\bigr).
\]
Here \(Y\) is a rational positive-definite approximation of the optimizer \(\rho^{-1/2}(\rho^{1/2}\sigma\rho^{1/2})^{1/2}\rho^{-1/2}\), and \(\Tr\rho Y\) and \(Y^{-1}\) are computed exactly. For a rank-\(3\) state the same bound is applied to the \(3\times3\) matrix \(W^{\mathsf T}\sigma W\), where \(\rho=WW^{\mathsf T}\). Only this upper bound on the fidelity, that is, a lower bound on \(G\), enters the decision. A H\"older lower bound with a rational near-polar factor shows that the enclosure is tight, to within about \(10^{-40}\). Method~2 evaluates \eqref{eq:bsw} twice: once in the labels used here, and once after permuting the tensor factors into the labelling of \cite{bsw} and applying (8.40) there as printed. Both give identical enclosures. As a negative control, it reports no violation of the mirror form of \eqref{eq:bsw} for the two search states, which satisfy that form.

\paragraph{Results.} Both methods certify the state of Theorem~\ref{thm:main}, the two search states of Section~\ref{sec:counterexample} and the state \(\rho_1\) of Proposition~\ref{prop:constant}. Their enclosures agree to all digits printed. Method~2 also certifies the rank-\(3\) states \(\rho_\star\) and \(\rho_1\) with the identity term removed. For the family \(\rho_t\), the exact expressions of Lemma~\ref{lem:sigma} and of \(N\,I\) are derived symbolically from the \(8\times8\) definition, and the identities are checked exactly. At \(t=1/10\) they agree with Method~2 for \(\rho_\star\) to \(25\) digits. These expressions are evaluated in ball arithmetic over rational cells covering \([1/20,\,0.150828]\), and the constant \(E(1/400)\) of Proposition~\ref{prop:family} is evaluated in the same way.

\paragraph{Data.} The rational states, both checkers, the symbolic and ball-arithmetic computations for the family, the floating-point checks of Sections~\ref{sec:counterexample} and~\ref{sec:constant} and all outputs are in the archive that accompanies this note,
\texttt{petz-cmi-certificates.zip}. Each command listed in its README runs in a few seconds on a laptop.

\end{document}